\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,textwidth=6.34in,textheight=9.23in,top=.865in,footskip=28pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,xcolor,graphicx,booktabs}
\definecolor{cross}{RGB}{21,83,167}
\definecolor{source}{RGB}{0,108,78}
\definecolor{web}{RGB}{116,46,149}
\usepackage[colorlinks,linkcolor=cross,citecolor=source,urlcolor=web,
 breaklinks=true,pdfauthor={twinheterodox},
 pdftitle={Carrying in opposite directions in a Lambert sum},
 pdfsubject={Sharp multiplicity thresholds for simultaneous real and b-adic expansions}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}

\newcommand{\thm}[1]{\hyperref[#1]{Theorem~\ref*{#1}}}
\newcommand{\lem}[1]{\hyperref[#1]{Lemma~\ref*{#1}}}
\newcommand{\sect}[1]{\hyperref[#1]{\S\ref*{#1}}}
\newcommand{\prop}[1]{\hyperref[#1]{Proposition~\ref*{#1}}}
\begin{document}
\begin{center}
{\fontsize{17}{20}\selectfont\bfseries Carrying in opposite directions in a Lambert sum\par}
\vspace{9pt}
{\large twinheterodox\par}
{\small Prepared with Codex\par}
\end{center}

\begin{abstract}
We proved earlier that there are uncountably many ways to select
fractions from \(1/7,1/15,1/31,\ldots\) that sum to exactly \(1/2\),
using each fraction at most three times. Write the selected fractions
in binary and add them again, carrying each pair of ones to the right.
We prove that only an exponentially small fraction of all \(m\)-bit
strings can appear in columns \(3\) through \(m+2\). Yet allowing a
fourth copy of each fraction lets us spell any prescribed infinite
message from column \(3\) onward while keeping the sum exactly \(1/2\).
Seeing one bit ahead suffices. If we must choose how many copies
to take as each bit arrives, the minimum is five.

For every integer base \(b\ge2\), using the fractions \(1/(b^n-1)\)
for \(n\ge3\), we prove that \(b^2\) copies per fraction are
necessary and sufficient to realize every message at ordinary
sum \(1/b\). At and above this threshold we give the interval of
ordinary sums attainable for each message. Below it, fixing either
reading leaves a set of upper box dimension strictly less than one
for the other. Without advance notice we prove that the minima
are 11 copies at sum \(1/3\) in base three and 19 copies at sum
\(1/4\) in base four.
\end{abstract}

\section{Two ways to add the same columns}\label{intro}

Can we make exactly \(1/2\) by adding copies of \(1/7,1/15,1/31,\ldots\)?
Taking every fraction once falls short. Allowing two copies of each
suffices by Kakeya's interval argument \cite[p.~251]{Kakeya}.
In earlier work \cite[Theorem~1 and \S4]{Normal} we proved that
with up to three copies there are uncountably many ways to obtain \(1/2\).

Can we choose the copies so that ordinary addition gives the
terminating binary expansion \(1/2=(0.1000\ldots)_2\), yet reversing
the direction of carrying spells out any message we like?

Take two copies of \(1/7\), one of \(1/15\), two of \(1/31\)
and four of \(1/63\) to start. Each copy of \(1/7\) puts a one
in every third binary place after the point, since
\[
          \frac17=\frac1{2^3}+\frac1{2^6}+\frac1{2^9}+\cdots .
\]
Count the ones in each column before carrying. Column 6 gets two
from \(1/7\) and four from \(1/63\).

In ordinary addition each pair of ones sends a one to the left.
Now take the same column counts, start in column 3 and send
each pair to the \emph{right}. The bits left over, in order,
form the \emph{message}. No later choice can change a bit already read.

\begin{center}
\includegraphics[width=.94\linewidth]{diagram.pdf}
\end{center}

Carrying right, column 6 receives one more unit. It keeps a one
and sends three to column 7. Carrying left, it receives two,
keeps a zero and sends four to column 5. The two units sent left
from column 3 combine to put a one in column 1. The carry entering
column 8 from the right uses the continuation in \sect{example}.

\subsection{Can the message be chosen freely?}

First consider the sum alone. Since \(2^{-n}<1/(2^n-1)<2^{1-n}\)
for \(n\ge3\), taking every fraction once gives less than \(1/2\)
and taking each twice gives more. Why can we hit \(1/2\) exactly?
Take as many copies of each fraction as possible, up to two, without
overshooting. If we take both, the remainder and the available total
decrease by the same amount. If we take fewer, the remainder is less
than the current fraction, while the available total from later terms
exceeds \(2\sum_{j>n}2^{-j}=2^{1-n}\). Thus the remainder never
exceeds the available total, which tends to zero.

For the message alone one copy suffices. Adding one copy of the
next fraction flips the current bit without changing any earlier bit.
If we allow at most \(D\) copies per fraction, how large must \(D\)
be to meet both requirements?

\begin{theorem}\label{binary}
For the list above with ordinary sum \(1/2\), the least \(D\)
that allows every infinite binary message depends on when the
choices must be made.
\begin{center}
\begin{tabular}{@{}lc@{}}
\toprule
Message bits available when choosing a multiplicity & Least \(D\)\\
\midrule
The entire message & 4\\
All bits through the current bit and one more & 4\\
All bits through the current bit & 5\\
\bottomrule
\end{tabular}
\end{center}
With \(D=3\), at most \(O(2^{(1-\delta)m})\) of the \(2^m\)
binary strings of length \(m\) can occur as the first \(m\) bits of a
message, for some \(\delta>0\).
\end{theorem}

The last two rows require a single rule that works for all
messages. For instance, the last row requires a decision on
the number of copies of \(1/7\) from the first message bit alone.
The first row asks only for existence for each message.

Why is three a serious candidate? With three copies we have four
choices at every position. Even with the ordinary sum fixed at \(1/2\), the number of
possible prefixes of \(m\) multiplicities is of order \(2^m\),
the same order as the number of \(m\)-bit messages.
In fact, there are continuum many representations of \(1/2\) in
which every block of \(s\) multiplicities has limiting frequency
\(4^{-s}\), simultaneously for every \(s\ge1\). Both statements
follow from \cite[Theorem~1 and the prefix assertion in \S4]{Normal}
by prescribing zero copies at indices 1 and 2. The remainder is
strictly interior since \(3\sum_{n\ge3}1/(2^n-1)>3/4\).
The normal continuations have positive Hausdorff measure in
dimension \(1/2\) when read in base four. Each prefix through
\(m+2\) covers length \(4^{-(m+2)}\), so at least a constant
times \(2^m\) prefixes are needed. The unrestricted upper bound
in the cited theorem is \(O(2^{m+2})\).
Even so, many different choices produce the same message prefix.
Only an exponentially small fraction of the \(2^m\) strings occur.

\subsection{The two readings in any base}\label{definitions}

Fix an integer \(b\ge2\). For \(n\ge3\) put \(w_n=1/(b^n-1)\)
and let \(a_n\in\{0,\ldots,D\}\) count the copies of \(w_n\).
The ordinary sum and its column counts are
\begin{equation}\label{ordinary}
        S(a)=\sum_{n\ge3} a_n w_n
           =\sum_{v\ge3} F_a(v)b^{-v},
       \qquad F_a(v)=\sum_{\substack{n\mid v\\n\ge3}}a_n .
\end{equation}
Indeed \(w_n=\sum_{h\ge1}b^{-hn}\), and the series converge
absolutely. In the opposite direction start with \(c_3=0\) and set
\begin{equation}\label{right}
        F_a(v)+c_v=e_v+b c_{v+1},\qquad
                      0\le e_v<b,\qquad v\ge3 .
\end{equation}
The message is \(e_3,e_4,\ldots\). Its first \(m\) digits, with
the first digit assigned the units place, specify the residue
\begin{equation}\label{residues}
         \sum_{v=3}^{m+2} e_v b^{v-3}
              \equiv\sum_{v=3}^{m+2} F_a(v)b^{v-3}\pmod{b^m}.
\end{equation}
For example, the first six message bits in the diagram specify
\(0+0+4+8+0+32=44\) modulo 64.

We use \(\Z_b\) for the compatible sequences of residues modulo
\(b^m\), equivalently the infinite messages. This notation needs
no primality assumption on \(b\). The reverse reading is
\begin{equation}\label{reverse}
        R(a)=\sum_{v\ge3}F_a(v)b^{v-3}
             =\sum_{n\ge3}a_n b^{n-3}u_n\quad\text{in }\Z_b,
         \qquad u_n=\frac1{1-b^n}.
\end{equation}
The fraction \(u_n\) means the inverse of \(1-b^n\) modulo
every \(b^m\). The identity follows by summing
\(1+b^n+b^{2n}+\cdots\) at each finite precision. In particular
the message and the ordinary sum come from the very same columns.
The ordinary sum uses column 3 with weight \(b^{-3}\), while
the reverse reading gives it weight one.

\subsection{Main results}

Write \(T_i=\sum_{n>i}w_n\) for \(i\ge2\).
A message prefix of length \(m\) means one residue modulo \(b^m\).
A real interval of length \(b^{-m}\) gives the comparable scale
on the ordinary side.

\begin{theorem}[The threshold]\label{threshold}
The least \(D\) for which every message can be realized with
\(S(a)=1/b\) is \(b^2\). More precisely, for each \(D\ge b^2\)
and each message, the attainable ordinary sums form a closed
interval, with endpoints given in \eqref{endpoints}. The intersection
of all these intervals is exactly
\begin{equation}\label{common}
          I_D=[(b-1)T_2,\ (D-b+1)T_2] .
\end{equation}
For any prescribed sum in \(I_D\), the multiplicity at \(n\)
can be chosen using only \(e_3,\ldots,e_{n+1}\).
\end{theorem}

\begin{theorem}[Uniform bounds below the threshold]\label{thin}
Let \(0\le D\le b^2-1\). Put
\begin{equation}\label{delta}
               \delta_b=\frac{(b-1)^4}{90\,b^6\log b},
\end{equation}
where logarithms are natural. For every \(m\ge1\) the following hold.
\begin{enumerate}
\item[(i)] Restrict \(S(a)\) to any interval of length \(b^{-m}\).
Then \(R(a)\) takes at most \(O_b(b^{(1-\delta_b)m})\) different
residues modulo \(b^m\).
\item[(ii)] Prescribe \(R(a)\) modulo \(b^m\). Then all possible
\(S(a)\) are covered by \(O_b(b^{(1-\delta_b)m})\) intervals
of length \(b^{-m}\).
\end{enumerate}
\end{theorem}

In particular, fixing either reading exactly leaves upper box
dimension at most \(1-\delta_b\) for the other. For messages we
use distance \(b^{-l}\) when the common prefix has length \(l\).
The upper box dimension here is the upper limit of the logarithm
of the covering number at scale \(b^{-m}\), divided by \(m\log b\).

\begin{theorem}[Decisions without advance notice]\label{online}
If \(a_n\) may use only \(e_3,\ldots,e_n\), the least \(D\)
that works for \emph{all} prescribed sums in \(I_{b^2}\) and
all messages is \(b^2+b-1\). For the single target \(1/b\)
the least \(D\) is either \(b^2+b-2\) or \(b^2+b-1\).
For \(b=2,3,4\) the larger value is necessary, giving the
exact minima \(5,11,19\).
\end{theorem}

The positive construction uses the next message digit to locate
an overlap between two intervals of possible remainders. The
negative result has a different source. Two short patterns of
multiplicities make exactly the same contribution to both readings
at the precision in question. We must prove that this coincidence
still reduces the count exponentially after either reading has
been prescribed. Sections~\ref{count}--\ref{loss} supply the
argument. In \sect{extremes} we show that for almost every binary
message at sum \(1/2\), every representation with up to four
copies must use all four at more than \(m/75\,000\) of the first
\(m\) positions for all sufficiently large \(m\). We also bound
the Hausdorff dimension of the exceptional messages.

\subsection{Background and scope}\label{prior}

Erd\H{o}s \cite[pp.~63--64]{E48} used the divisor expansion
\eqref{ordinary} in his irrationality proof for the full Lambert
series. His question about arbitrary infinite selections
\cite[p.~105]{E88} is \href{https://www.erdosproblems.com/257}{Problem~257}.
We allow repetitions and leave the original question open.
Hong \cite[Lemma~2.6]{Pin} gives a carry criterion for
finite-order truncations at the target \(1/2\) and develops
the carry analysis in \cite[\S3]{Pin}. See also \cite[\S1]{Digits}
for the connection with divisor counts. Our counting proof uses
the dependence of a column on its divisors, related to Hong's
graph \cite[\S2]{Hong}. Recording carries at the ends of intervals
lets us decode earlier choices in either direction.

Simultaneous expansions have also been studied for geometric
weights. G\"unt\"urk \cite[Theorems~1--2]{Gunturk} considers one
sign sequence read in two real bases. His second statement allows
independently prescribed small reals in several distinct bases
sufficiently close to one. Hare and Sidorov \cite[\S1 and Theorem~1.2]{HS} study when the set of
pairs of real values contains a neighborhood of the origin.
Rossi and Thuswaldner \cite[\S\S4--6]{RT} use the same digits
in \(\R\times\Q_2\) for base \(-3/2\), within the theory of
rational self-affine tiles \cite[Definition~1 and Theorems~1--2]{ST}.
In our setting the contribution at \(n\) repeats at every multiple
of \(n\). No fixed geometric ratio describes the weights in
\eqref{ordinary} or \eqref{reverse}.

\section{The interval for a prescribed message}\label{interval}

Suppose we have already decided how many copies to take through
position \(i\). A copy taken earlier still contributes at later
multiples. We subtract its \emph{whole} contribution to both
readings. For \(i\ge2\) write
\[
       S_i(a)=\sum_{n>i}a_nw_n,\qquad
       R_i(a)=\sum_{n>i}a_n b^{n-i-1}u_n,\qquad
       W_i= R_i(1,1,\ldots).
\]
Thus \(S_2=S\), \(R_2=R\), and \(W_i\equiv1\pmod b\).
For \(n=i+1\) the recursions are
\[
       S_{n-1}=a_n w_n+S_n,\qquad
       R_{n-1}=a_n u_n+b R_n .
\]
In particular, the units digit of \(R_i\) is what we still
need at column \(i+1\) after allowing for the earlier choices.

\subsection{The smallest and largest sums}

For \(z\in\Z_b\) there is exactly one sequence of digits from
\(0,\ldots,b-1\) with \(R_i=z\). At position \(n=i+1\) take the
least nonnegative residue \(r\) of \(z\) modulo \(b\), since
\(u_n\equiv1\pmod b\). Continue with \((z-r u_n)/b\).
Division by \(b\) here removes a zero units digit. Write
\(\phi_i(z)\) for the ordinary sum of this sequence.

We use the strict inequalities
\begin{equation}\label{tail}
              b^{-n}<(b-1)T_n<w_n .
\end{equation}
The left inequality follows by replacing \(w_j\) by \(b^{-j}\).
For the right one sum \(w_{n+j}<b^{-j}w_n\). Compare the
single-copy separation argument of Kova\v{c} and Tao
\cite[Remark~4.1]{KT}.

\begin{lemma}\label{endpoint}
For each \(D\ge b-1\), the least and greatest values of \(S_i\)
at \(R_i=z\) are respectively
\begin{equation}\label{endpoints}
            \phi_i(z),\qquad D T_i-\phi_i(D W_i-z).
\end{equation}
Consequently the intersection over \(z\) of the closed intervals
between these endpoints is
\([(b-1)T_i,(D-b+1)T_i]\), understood as empty if reversed.
\end{lemma}
\begin{proof}
At the first difference from the least-residue sequence a competing
digit must exceed the chosen digit by at least \(b\). The resulting
increase of at least \(b w_n\) exceeds the entire remaining sum
of the least-residue sequence by \eqref{tail}. This proves minimality
even among all nonnegative sequences of finite sum. Replacing
\(a_n\) by \(D-a_n\) proves maximality. The maximum of \(\phi_i\)
is \((b-1)T_i\), attained by the constant row of digits \(b-1\).
Translation and reflection permute \(\Z_b\), giving the assertion
about the intersection.
\end{proof}

This also explains why the list begins at \(1/7\).
If we included \(1/3\) and started the message at column 2,
there would be an impossible message even with arbitrarily many
copies. Prescribe the reverse reading of one copy of each fraction
from \(1/3\) onward. By the same minimality argument its least
ordinary sum is \(T_1>1/2\). In any base, \(b-1\) copies from
column 2 onward similarly force at least \((b-1)T_1>1/b\).

Do the endpoints in \eqref{endpoints} enclose any gaps?
At the next digit, a
prescribed message allows us to move in steps of \(b\) copies.
Can the remaining terms make up the jump of \(b w_n\)?
Kakeya's interval argument \cite[p.~251]{Kakeya} compares this
jump with the available tail. Here changing the digit also
changes the remaining message, hence both endpoints of the
remaining interval.

\subsection{One extra digit decides between adjacent choices}\label{switch}

Let \(D\ge b^2\) and let \(z\) be the required reverse reading
at the cut before \(n\). For each \(0\le d\le D\) with
\(d\equiv z\pmod b\), put
\[
    z_d=(z-d u_n)/b,\qquad
    L_d=d w_n+\phi_n(z_d),\qquad
    H_d=d w_n+D T_n-\phi_n(D W_n-z_d).
\]
These are the endpoints conditional on \(a_n=d\). Each of
\(L_d,H_d\) increases strictly with \(d\) along the allowed
progression, by \eqref{tail}.

\begin{lemma}\label{switchlemma}
For consecutive allowed digits \(d,d+b\), let \(c\) be the least
nonnegative residue of \(z_{d+b}\) modulo \(b\). Then
\begin{equation}\label{switchpoint}
             L_{d+b}<(d+b)w_n+(c+1)w_{n+1}<H_d .
\end{equation}
The middle quantity can be computed from \(z\bmod b^2\).
\end{lemma}

\begin{proof}
The leading digit in \(\phi_n(z_{d+b})\) is \(c\), and its
remaining tail is less than \(w_{n+1}\) by \eqref{tail}.
This gives the first inequality.

For the second, start with \(D=b^2\). The two messages controlling
the possible gap have sum
\[
             z_{d+b}+(b^2 W_n-z_d)=b^2 W_n-u_n
                          \equiv -1\pmod b .
\]
Their first digits must therefore add to \(b-1\), since each is
between zero and \(b-1\). In particular the second starts with
\(b-1-c\). Thus
\[
           \phi_n(b^2W_n-z_d)<(b-c)w_{n+1}.
\]
The two first digits cannot both be expensive. Bounding both
by \(b-1\) separately would lose the overlap we need.

For \(D>b^2\), add \(D-b^2\) to every digit in the minimizing
sequence for \(b^2W_n-z_d\). Minimality gives
\[
      \phi_n(D W_n-z_d)\le
      \phi_n(b^2 W_n-z_d)+(D-b^2)T_n .
\]
These estimates hold for any \(z_d\), including when \(d+b>b^2\).
It now suffices to check
\begin{equation}\label{slack}
                 b w_n+(b+1)w_{n+1}< b^2 T_n .
\end{equation}
After multiplication by \(b^n\), the left side is
\[
      b+1+\frac1b+\frac{b}{b^n-1}
                       +\frac{b+1}{b(b^{n+1}-1)} .
\]
Since \(n\ge3\), the last two terms sum to less than
\[
     \frac b{b^3-1}+\frac{b+1}{b(b^3-1)}
                        =\frac1{b(b-1)} .
\]
The result is less than \(b^2/(b-1)\), which is less than
\(b^n b^2 T_n\) by \eqref{tail}. Finally \(z_{d+b}\bmod b\)
only requires \(z\bmod b^2\).
\end{proof}

\begin{proof}[Proof of the positive assertions of \thm{threshold}]
Start at any cut with an ordinary remainder \(y\) in the interval
\eqref{endpoints} for the required residual message \(z\).
The first \(L_d\) and last \(H_d\) are the endpoints of that interval
by \lem{endpoint}. Start with the smallest allowed \(d\). While
\(d+b\le D\), move from \(d\) to \(d+b\) if
\[
                    y\ge (d+b)w_n+(c+1)w_{n+1},
\]
using \(c\) as in \lem{switchlemma}. Otherwise stop. Each move
leaves \(y\) above the new lower endpoint. When we stop, \(y\)
is at most the current upper endpoint. Hence we can take \(a_n=d\)
and continue with \(y-d w_n\) and \(z_d\).

At each step the ordinary remainder lies in \([0,D T_n]\),
which shrinks to zero. Each step also settles another message digit.
This proves that the entire interval is attained. At position \(n\)
the current \(z\bmod b^2\) is known from the earlier choices and
\(e_3,\ldots,e_{n+1}\), by the reverse recursion. The rule therefore
uses one digit of advance notice. For rational targets all the
comparisons are rational.

By \lem{endpoint} the common interval is \eqref{common}. It contains
\(1/b\) in its interior, since
\[
    (b-1)T_2<w_2<1/b,\qquad
    (b^2-b+1)T_2>\frac{b^2-b+1}{b^2(b-1)}>1/b .
\]
\end{proof}

\subsection{A binary example}\label{example}

Prescribe the message \(0,0,1,1,0,1,0,0,\ldots\), with all
subsequent bits zero. Its value in \(\Z_2\) is 44. We take
\(D=4\) and start with \(y=1/2\). Since \(u_n\equiv1\pmod4\),
one can compare neighboring even or odd choices using just the
entries below. The last column gives the choice of our rule.
\begin{center}
\begin{tabular}{@{}crccc@{}}
\toprule
\(n\)& Ordinary remainder before \(n\)& \(z\bmod4\) & Allowed \(d\)& \(a_n\)\\
\midrule
3 & \(1/2\)           & 0 & \(0,2,4\) & 2\\
4 & \(3/14\)          & 1 & \(1,3\)   & 1\\
5 & \(31/210\)        & 2 & \(0,2,4\) & 2\\
6 & \(541/6510\)      & 2 & \(0,2,4\) & 4\\
7 & \(383/19530\)     & 1 & \(1,3\)   & 1\\
8 & \(29111/2480310\) & 2 & \(0,2,4\) & 2\\
\bottomrule
\end{tabular}
\end{center}

At the first step the two switching points are
\(2/7+2/15=44/105\) and \(4/7+1/15=67/105\). They straddle
\(1/2\), so the rule takes two copies. At column 8 the required
message bit is one. The earlier choice of \(1/15\) already puts
one in this column, and two units arrive from column 7. Thus
\(a_8\) must be even.

What does the next bit tell us? If it is zero, as in this example,
then \(z\bmod4=2\), and the switching point for going from zero
to two copies is \(2/255+1/511\). If it is one, then \(z\bmod4=0\)
and the switching point is \(2/255+2/511\). We have
\begin{equation}\label{twocases}
      \frac2{255}+\frac1{511}
       <\frac{29\,111}{2\,480\,310}
       <\frac2{255}+\frac2{511}.
\end{equation}
The rule takes two copies in the first case and none in the second.
Indeed the switch to four copies is above the remainder in either
case. The first five choices agree because the first six message bits
agree. Next we will see why some decision of this kind is unavoidable.

\section{What if each choice is due immediately?}\label{now}

Suppose the ordinary target is given at the start. The digit
\(a_n\) must be chosen when \(e_n\) arrives. After the decision
the entire future message is still free, so the new real remainder
must be achievable for \emph{every} residual message. This forces
a stronger restriction than membership in the interval for one
particular message.

\begin{lemma}\label{live}
A rule without advance notice must leave its ordinary remainder
after \(n\) in
\[
           J_n(D)=[(b-1)T_n,(D-b+1)T_n]
\]
whenever \(D\ge b-1\). If
\begin{equation}\label{spacing}
          (D-2b+2)T_n\ge b w_n\qquad(n\ge3),
\end{equation}
there is such a rule for every starting target in \(J_2(D)\).
\end{lemma}
\begin{proof}
After fixing the message digits through \(n\) the same choices
have been made for every continuation. The residual message runs
through all of \(\Z_b\), since the previous contributions are
fixed and the higher digits arbitrary. Necessity follows from
\lem{endpoint}.

Conversely, for any required residue \(r\) at position \(n\)
the possible ordinary remainders before this choice that allow
a new remainder in \(J_n(D)\) form the union of
\[
          d w_n+J_n(D),\qquad
          0\le d\le D,\quad d\equiv r\pmod b.
\]
Successive intervals overlap by \eqref{spacing}. The smallest
allowed \(d\) is at most \(b-1\), and the largest is at least
\(D-b+1\). Thus their union covers \(J_{n-1}(D)\).
Choose any suitable \(d\), with a fixed tie rule, and iterate.
The remainders tend to zero.
\end{proof}

\begin{proof}[Proof of \thm{online}]
At \(D=b^2+b-1\), \eqref{tail} gives
\[
      (D-2b+2)T_n>
       b^{-n}\left(b+\frac1{b-1}\right)>b w_n \qquad(n\ge3).
\]
This proves sufficiency. For \(D_0=b^2+b-2\), the opposite
strict inequality holds because
\((D_0-2b+2)T_n=b(b-1)T_n<b w_n\).
At the first step require \(e_3=b-1\). The intervals for
\(d=b-1\) and \(d=2b-1\) leave a gap
\[
  \big((b-1)w_3+(D_0-b+1)T_3,\quad
                (2b-1)w_3+(b-1)T_3\big).
\]
This gap lies inside \(I_{b^2}\) since \(2b-1\le b^2-b+1\).
Any target in it rules out a rule for the whole interval at
\(D_0\), and hence at any smaller allowance.

For the particular target \(1/b\), try \(D=b^2+b-3\).
To leave a remainder in \(J_3(D)\) the first digit \(d\)
must satisfy
\[
 b^2-\frac1b-(b^2-2)\frac{T_3}{w_3}\le d\le
 b^2-\frac1b-(b-1)\frac{T_3}{w_3}.
\]
Since \(1-b^{-3}<(b-1)T_3/w_3<1\), the lower bound exceeds
\(b^2-b-1\) and the upper bound is less than \(b^2-1\).
The integers from \(b^2-b\) through \(b^2-2\) miss a residue
class, so we cannot handle every first message digit.

\smallskip\noindent
\emph{A finite test for a common rule.}
We now test the remaining allowance \(D_0=b^2+b-2\).
Just before column \(n\), let \(y\) be the ordinary remainder
and \(g_n\) the incoming rightward carry plus the contributions
from earlier copies. For a requested digit \(e_n\) we need
\(g_n+d\equiv e_n\pmod b\). Before \(e_n\) arrives we must be ready for all \(b\) possible
digits. Hence the candidates \(d\) must include \emph{every}
residue class modulo \(b\).

By \lem{live} we require
\[
     (b-1)T_n\le y-dw_n\le (b^2-1)T_n .
\]
We use the slightly weaker test
\begin{equation}\label{necessary}
         1<b^n(y-dw_n)< b+1+\frac b{b^{n+1}-1}.
\end{equation}
Indeed, summing \(w_i-b^{-i}=b^{-2i}/(1-b^{-i})\) gives
\[
  0<T_n-\frac{b^{-n}}{b-1}
           <\frac{b^{-2n}}{(b^2-1)(1-b^{-n-1})}.
\]
The interval for \(d\) in \eqref{necessary} has length
\((1-b^{-n})(b+b/(b^{n+1}-1))<b\).
Hence at most one candidate has the required residue. Even this
weaker test forces all preceding choices in the examples below.

For \(b=2\) request \(001101\) in arrival order. The choices force
the same ordinary remainders as in \sect{example} until a decision
becomes impossible.
\begin{center}
\begin{tabular}{@{}ccccc@{}}
\toprule
Column & Pass \eqref{necessary} & Incoming carry plus earlier ones
        & Message bit & Forced choice\\
\midrule
3 & \(1,2\)&0&0&2\\
4 & \(1,2\)&1&0&1\\
5 & \(2,3\)&1&1&2\\
6 & \(3,4\)&3&1&4\\
7 & \(0,1\)&3&0&1\\
8 & \(1\)&3&1&None\\
\bottomrule
\end{tabular}
\end{center}
At column 8 the choice zero fails the upper bound since
\(256\cdot29\,111/2\,480\,310>3+2/511\), and two or more fail
the lower bound. The only candidate, one, gives the wrong bit.
This rules out a common rule. The message itself is possible,
as \eqref{twocases} demonstrates.

For bases three and four we give the full calculation in compact
form. Start again at \(y=1/b\), \(c_3=0\). Each entry \(l\)--\(r\)
denotes all integers from \(l\) to \(r\) passing \eqref{necessary}
within \([0,D_0]\). In each column select the unique \(d\)
in this range with \(g_n+d\equiv e_n\pmod b\), subtract \(dw_n\)
from \(y\), and put \(c_{n+1}=(g_n+d-e_n)/b\). To obtain
\(g_{n+1}\), add the multiplicities at proper divisors of \(n+1\)
to \(c_{n+1}\), starting with divisor 3.
\begin{center}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
\(b=3,\ D_0=10\) & \multicolumn{6}{c}{Message \(010021\)}\\
\midrule
Column \(n\)&3&4&5&6&7&8\\
Pass \eqref{necessary}&5--7&5--7&6--8&5--7&3--5&7--8\\
\(g_n\)&0&2&2&9&5&7\\
\(e_n\)&0&1&0&0&2&1\\
Forced \(d\)&6&5&7&6&3&None\\
\bottomrule
\end{tabular}

\medskip
\small
\setlength{\tabcolsep}{3.4pt}
\begin{tabular}{@{}l*{11}{r}@{}}
\toprule
\(b=4,\ D_0=18\) & \multicolumn{11}{c}{Message \(02032220112\)}\\
\midrule
Column \(n\)&3&4&5&6&7&8&9&10&11&12&13\\
Pass \eqref{necessary}&11--14&11--14&12--15&11--14&12--15&13--16&4--7&0--3&11--14&8--11&3--5\\
\(g_n\)&0&3&3&16&6&15&19&19&5&38&12\\
\(e_n\)&0&2&0&3&2&2&2&0&1&1&2\\
Forced \(d\)&12&11&13&11&12&15&7&1&12&11&None\\
\bottomrule
\end{tabular}
\end{center}
In base three the last possible totals \(g_n+d\) are 14 and 15,
neither congruent to 1 modulo 3. In base four they are 15, 16
and 17, none congruent to 2 modulo 4. Thus \(D_0+1\) is necessary
in all three cases. The file \texttt{checks/verify.py} in the
\hyperref[check]{verification archive} checks each row by exact
arithmetic.
\end{proof}

For \(b\ge5\) our bounds for the single sum \(1/b\) leave two
possibilities. A prefix on which \eqref{necessary} forces failure
would establish the larger minimum for that base. Passing the
test for a finite number of steps does not establish a rule for
all messages.

\section{Counting records after one reading is fixed}\label{count}

We now prove the bound for up to \(b^2-1\) copies. Since smaller
allowances just remove possibilities, we work with the full
alphabet \(0,\ldots,b^2-1\). Each multiplicity contains two
base-\(b\) digits. Fixing one reading appears to consume one
digit per position, leaving just enough freedom to specify the
other reading. We must find where the remaining freedom is lost.

\subsection{A coincidence in both directions}

In base two look at the two four-position patterns
\[
                        2\,0\,0\,2,\qquad 0\,3\,3\,0 .
\]
With place values \(8,4,2,1\) both totals are 18. With place
values \(1,2,4,8\) both totals are again 18. The same identity
in base \(b\) uses the patterns
\begin{equation}\label{words}
       A=(b,0,0,b),\qquad B=(0,h,h,0),\qquad h=b^2-b+1 ,
\end{equation}
since \(b(1+b^3)=h(b+b^2)\). Both fit in the alphabet.

The multiplicities also contribute at later multiples of their
positions. To keep those repetitions out of the calculation,
cut the column counts at \(N\) and make the exchange strictly
above \(N/2\). For \(m=N-2\) define two integers
\begin{equation}\label{finite}
      L_N=\sum_{v=3}^N b^{N-v}F_a(v),\qquad
      P_N=\sum_{v=3}^N b^{v-3}F_a(v).
\end{equation}
Exchanging \(A\) and \(B\) in any four consecutive positions
above \(N/2\) through \(N\) leaves \emph{both integers} unchanged.
In particular it preserves their residues modulo \(b^m\).
The exchange need not preserve the infinite ordinary sum.

\subsection{How many patterns can we discard?}

The same exchange works whenever the resulting entries stay in
the alphabet. In a block \((l,r,t,u)\) satisfying
\begin{equation}\label{eligible}
                  l,u\ge b,\qquad r,t\le b-2 ,
\end{equation}
replace the entries by \((l-b,r+h,t+h,u-b)\), with \(h\) from
\eqref{words}. The new middle entries lie between \(h\) and
\(b^2-1\), so this block no longer satisfies \eqref{eligible}.
In base two we can thus discard \(2002,2003,3002,3003\).
In general the fraction of all length-four blocks we can discard is
\begin{equation}\label{fraction}
          f_b=\frac{(b^2-b)^2(b-1)^2}{b^8}
                      =\frac{(b-1)^4}{b^6}.
\end{equation}

In fact these exchanges account for every coincidence of both
four-place totals. If two different blocks agree in both directions,
their difference polynomial has roots \(b\) and \(1/b\), hence
equals
\[
          (v+wX)(X-b)(bX-1).
\]
The coefficients \(v,w\) are integers of magnitude at most \(b-1\),
since the two endpoint differences are multiples of \(b\) by
reduction of the totals modulo \(b\). The middle differences are
\(bw-(b^2+1)v\) and \(bv-(b^2+1)w\). If either parameter has
magnitude at least two, one difference has magnitude at least
\(2(b^2+1)-b(b-1)>b^2-1\). If exactly one parameter is zero
or they have opposite signs, one difference again exceeds the
allowed magnitude. Thus \(v=w=\pm1\), as claimed.

The problem is to obtain the saving \eqref{fraction} after one
reading has been fixed. Its digits already impose restrictions
on the blocks, so simply multiplying the number of admissible
records by \(1-f_b\) would be unjustified.

\subsection{What one output leaves free}\label{bands}

Write
\[
      a_v=b H_v+E_v,\qquad 0\le H_v,E_v<b,\qquad
      G_v=\sum_{\substack{d\mid v\\3\le d<v}}a_d .
\]
Thus \(F_a(v)=G_v+bH_v+E_v\).
For either of the two residues in \eqref{finite}, the usual
finite addition starts with carry zero. The output digit \(o_v\)
and the incoming and outgoing carries satisfy
\begin{equation}\label{carry}
         G_v+bH_v+E_v+C_{\rm in}(v)=o_v+bC_{\rm out}(v).
\end{equation}
For \(L_N\) process \(v=N,N-1,\ldots,3\), and for \(P_N\)
process \(v=3,4,\ldots,N\). The outgoing carry at each step
is the incoming carry at the next. In either direction the
specified residue fixes all \(m\) output digits.

Partition \([3,N]\cap\Z\) into consecutive intervals, called
bands, each with largest index less than twice its smallest.
Every proper divisor of a position lies below its band. Store
the carry entering each band in the applicable direction.
As \(F_a(v)\le(b^2-1)N\), all carries are at most
\((b+1)N\) by induction. With \(O(\log N)\) bands the total
number of carry lists is \(\exp(O_b(\log^2 N))\).

Given the list and all \(m\) high digits \(H_v\), recover the
multiplicities by visiting the bands from smallest to largest.
Inside each band use the direction for the chosen output.
All \(G_v\) there are known from earlier bands. Reduction of
\eqref{carry} modulo \(b\) gives \(E_v\), after which the
equation gives \(C_{\rm out}(v)\). This proves injectivity, even
though arbitrary data might lead to inconsistent carries across
band boundaries.

We have described a record with one free digit per position
and a short list of carries. To exclude the patterns in
\eqref{eligible} we need \emph{both} digits in many four-position windows.
We next show that their low digits can replace suitably chosen
high digits far below the windows.

\section{Seeing both digits in many windows}\label{windows}

Fix one output residue and the carries entering the bands.
Put \(\sigma=1\) for \(L_N\) and \(\sigma=-1\) for \(P_N\),
so the next column after \(q\) in processing order is
\(q-\sigma\).

Suppose we change the high digit at \(d\) by \(\Delta\)
without changing its low digit. At a multiple \(q=pd\) this
adds \(b\Delta\) to \(G_q\). On its own, this change leaves
\(E_q\) untouched and adds \(\Delta\) to the outgoing carry.
Thus \(E_{q-\sigma}\) has to change by \(-\Delta\) modulo \(b\).
If we can isolate this effect, we can recover the high digit at
\(d\) from the low digit at \(q-\sigma\).

\subsection{Five bands}\label{tracking}

Which earlier positions can influence a column near the end?
Above \(5N/6\) we will use the divisors obtained by dividing by
2, 3 and 5. We also need to account for division by 4. Dividing
by any integer at least 6 leaves a quotient at most \(N/6\). This suggests reserving the following
five bands in the partition of \sect{bands}.
\[
          B_h=\left(\frac{5N}{6h},\frac Nh\right]\cap\Z,
                  \qquad h=1,\ldots,5 .
\]
They are disjoint since \(1/(h+1)\le5/(6h)\) for \(1\le h\le4\).
Each has largest index less than twice its smallest for large \(N\).
Split the gaps at powers of two to get \(O(\log N)\) bands in all.

We want both digits at many positions in \(B_1\). We will erase
high digits only in \(B_2,B_3,B_5\). Thus the recurrence with the
stored carries determines every multiplicity through \(N/6\) before
any erasure is encountered. For \(v\in B_h\) and \(k\ge2\)
dividing \(v\), either \(v/k\le N/6\) if \(hk\ge6\), or
\(v/k\in B_{hk}\). The table lists all possible sources of
proper inputs above \(N/6\).
\[
 \begin{array}{c|c}
 \text{Position of }v &\text{Possible bands for proper divisors of }v
                          \text{ above }N/6\\ \hline
 B_5,\ B_4,\ B_3&\text{none}\\
 B_2&B_4\\
 B_1&B_2,\ B_3,\ B_4,\ B_5 .
 \end{array}
\]
In particular \(B_4\) is fixed. All proper inputs to the three
source bands \(B_2,B_3,B_5\) are fixed as well.
A change in \(B_p\), \(p=2,3,5\), can reach \(B_1\) only by
direct multiplication by \(p\). Changes in the intervening gaps
cannot contribute, since their positions are absent from the
table and the entering carries are fixed.

\subsection{Two windows per thirty columns}\label{positions}

Take four consecutive images \(Q,\ldots,Q+3\) in \(B_1\).
We want to store the low digits at \(Q-\sigma,\ldots,Q+3-\sigma\).
For each image we need a source obtained by division by 2, 3 or 5.
Choose
\begin{equation}\label{window}
          5N/6+1<Q\le N-4,\qquad Q\equiv 2\ \text{or}\ 25\pmod{30}.
\end{equation}
Assign the divisors in order as follows.
\begin{center}
\begin{tabular}{@{}ccccc@{}}
\toprule
\(Q\bmod30\)&\(Q\)&\(Q+1\)&\(Q+2\)&\(Q+3\)\\
\midrule
2&2&3&2&5\\
25&5&2&3&2\\
\bottomrule
\end{tabular}
\end{center}
For each image \(q\) with assigned divisor \(p\), erase \(H_{q/p}\)
and store \(E_{q-\sigma}\) in its place.
The starts have successive spacings 23 and 7, so the windows
are disjoint. Two starts per 30 positions in the last sixth of
the columns give \(M=N/90+O(1)\) windows. Distinct
images divided by the same prime give distinct sources, and
different primes give disjoint source bands.

For example \(N=120,\ Q=115\) gives
\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Image \(q\)&115&116&117&118\\
\midrule
Divisor \(p\)&5&2&3&2\\
Erase high digit at \(q/p\)&23&58&39&59\\
Store low digit carrying left&114&115&116&117\\
Store low digit carrying right&116&117&118&119\\
\bottomrule
\end{tabular}
\end{center}
In the leftward calculation we recover the high digit at 59
first, from the low digit at 117. The position 117 is itself
the image of 39. The order of recovery matters.

\subsection{Recovering the erased digits}\label{decoder}

\begin{lemma}\label{injection}
For fixed output digits and entering carries the replacements
above give an injective description. In fact, order the images
\(q_j\) from largest to smallest for \(L_N\) and smallest to
largest for \(P_N\). Write \(h_j\) for the erased high digit
with image \(q_j\). With the other high digits fixed, the
stored digits satisfy
\begin{equation}\label{decode}
          E_{q_j-\sigma}\equiv
          f_j(h_1,\ldots,h_{j-1})-h_j\pmod b
\end{equation}
for functions \(f_j\) computable by \eqref{carry}.
\end{lemma}
\begin{proof}
Use the local recurrence in each band with its stored entering
carry, even if the carry leaving another band disagrees with it.
This lets us vary one \(h_j\) at a time.

Change \(h_j\) by \(\Delta\), holding all other high digits fixed.
At its source \(d=q_j/p\) the proper inputs are fixed, and so
is the incoming carry since all earlier positions in the source
band are unchanged. Equation~\eqref{carry} leaves \(E_d\)
unchanged, so \(a_d\) changes by \(b\Delta\). Any further changes
in that band occur later in processing order. None of the other
source bands changes.

Multiplication by \(p\) preserves the order, so the first change
to a proper input in \(B_1\) occurs at \(q_j\). There the change
is exactly \(b\Delta\). Hence \(E_{q_j}\) is unchanged and
the outgoing carry changes by \(\Delta\). The next possible
arrival from the same band is at least \(p\) positions away.
Consequently \(E_{q_j-\sigma}\) changes by \(-\Delta\) modulo \(b\).

A change at a later image cannot affect this stored digit.
Even if that image is \(q_j-\sigma\) itself, its own first
contribution is a multiple of \(b\) and leaves its low digit
unchanged. This proves \eqref{decode}.

To decode, insert the already recovered \(h_1,\ldots,h_{j-1}\)
and temporarily set every remaining erased digit to zero.
Compute the low digit at \(q_j-\sigma\) by \eqref{carry}.
Subtract the stored value from this computed value modulo \(b\)
to obtain \(h_j\). After the last step all the high digits
are known, so \sect{bands} recovers the full record.
\end{proof}

\section{The exponential loss}\label{loss}

\begin{proof}[Proof of \thm{thin}]
Put \(N=m+2\) and fix one residue in \eqref{finite} modulo \(b^m\).
First consider all finite records without requiring an infinite
continuation at any specified sum. For every pair of residues
attained, choose a representative avoiding \eqref{eligible}
in all the windows \([Q-\sigma,Q+3-\sigma]\) of \eqref{window}.
This is possible since each window lies above \(N/2\).
An exchange at one window preserves both integers and changes
no other selected window. Use the carry list of the resulting
representative.

For each list, \lem{injection} describes the representative by
\(m\) base-\(b\) digits. In each window all four high digits
were retained and all four low digits inserted. These eight
slots are disjoint from those for other windows. In each such set of eight slots a fraction
\(f_b\) of the \(b^8\) assignments is forbidden by \eqref{eligible}. Counting even descriptions with
inconsistent carries, we obtain at most
\begin{equation}\label{saving}
              \exp(O_b(\log^2 N))\, b^m(1-f_b)^M
\end{equation}
opposite residues. The product counts assignments to disjoint
slots and assumes no independence of actual multiplicities.

It remains to pass from truncated columns to the infinite readings.
The reverse residue is exact by \eqref{residues}. For the ordinary
sum, \(F_a(v)\le(b^2-1)v\) gives
\begin{equation}\label{margin}
        0\le S(a)-b^{-N} L_N\le
            (b^2-1)\sum_{v>N} v b^{-v}=O_b(N b^{-N}).
\end{equation}
Thus one interval of length \(b^{-m}\) for \(S\) allows
\(O_b(N)\) integers \(L_N\), each subject to \eqref{saving}.
Conversely a residue of \(L_N\) has only \(O_b(1)\) possible
integer lifts because \(0\le b^{-N}L_N\le(b^2-1)T_2\).
For each lift, \eqref{margin} costs at most \(O_b(N)\)
intervals of length \(b^{-m}\).

By \eqref{window}, \(M=N/90+O(1)\). Since
\(-\log(1-f_b)>f_b\), the strict difference absorbs the cost of
the carry lists and the polynomial factors above. More explicitly,
the logarithm of either count is at most
\[
     m\log b+\frac{m}{90}\log(1-f_b)+O_b(\log^2 m)
             \le (1-\delta_b)m\log b
\]
for all sufficiently large \(m\). Enlarge the implied constant
for the remaining \(m\). This proves \eqref{delta} is admissible,
without asserting optimality.
\end{proof}

At a fixed ordinary sum, realizing every message would require
all \(b^m\) residues for every \(m\). This contradicts \thm{thin}
below \(b^2\) copies and completes \thm{threshold}. Taking
\(b=2\) and using \thm{online} proves \thm{binary}.

\section{How often is the last copy needed?}\label{extremes}

Four copies suffice in the binary problem. Could we get by with
three except on a sparse set of positions, perhaps chosen after
seeing the message? We can bound the size of the exceptional set
on which this is possible. For \(0<\eta<1/2\) write
\[
          H(\eta)=-\eta\log\eta-(1-\eta)\log(1-\eta).
\]

\begin{corollary}\label{density}
Take \(D=b^2\) and choose \(0<\eta<1/2\) with
\(H(\eta)<\delta_b\log b\), where \(\delta_b\) is given by
\eqref{delta}. Fix either an ordinary sum in \(I_D\) or
an arbitrary message. Among the attainable values of the other
reading, outside a set of Hausdorff dimension at most
\begin{equation}\label{exceptional}
              1-\delta_b+\frac{H(\eta)}{\log b}<1,
\end{equation}
the following holds for every sufficiently large \(m\).
In \emph{every} representation of the pair, more than \(\eta m\)
of the first \(m\) multiplicities equal \(D\), and more than
\(\eta m\) equal zero.
\end{corollary}

\begin{proof}
Suppose at most \(\eta m\) multiplicities equal \(D\) among
positions \(3,\ldots,m+2\). Specify their locations and replace
these entries by zeros. Discard all multiplicities beyond \(m+2\).
The resulting record uses at most \(D-1\) copies. The marked
locations specify exact changes in both readings, including
their contributions at later multiples. The discarded tail
changes the ordinary sum by at most \(D T_{m+2}=O_b(b^{-m})\)
and does not affect the message modulo \(b^m\).

If we fixed the ordinary sum, the modified sum lies in a known
interval of length \(O_b(b^{-m})\). By \thm{thin}(i), for
each choice of locations the original messages then lie in
\(O_b(b^{(1-\delta_b)m})\) cylinders with \(m\) specified digits.
If we fixed the message, the modified residue is known, so
\thm{thin}(ii) covers the original sums by as many intervals
of length \(O_b(b^{-m})\).

In either direction, allowing every set of marked locations
multiplies the count by at most
\[
             \sum_{j\le\eta m}\binom mj\le\exp(mH(\eta)),
\]
by the binomial theorem. Replacing \(a_n\) by \(D-a_n\)
reflects \(S\) about \(D T_2/2\) and sends \(R\) to \(D W_2-R\),
an isometry of the message space. This gives the same cover for
too few zeros.

For any \(s\) greater than the bound in \eqref{exceptional},
the sum over \(m\) of the \(s\)-powers of the covering diameters
is therefore bounded by a constant times
\[
           \sum_{m\ge1}
             \exp\big(m[(1-\delta_b-s)\log b+H(\eta)]\big)<\infty .
\]
The covers from arbitrarily large \(m\) onward give zero
\(s\)-dimensional Hausdorff measure for the set covered infinitely
often. At each \(m\) we included every pair admitting even one
offending representation. This gives a common starting length
for all representations of each nonexceptional pair.
\end{proof}

In particular the exceptional set is null for ordinary length
or for independent uniform message digits, as applicable.
In base two, \(\delta_2\log2=1/5760\) and
\[
 H(1/75\,000)<\frac{1+\log 75\,000}{75\,000}
           <\frac{13}{75\,000}<\frac1{5760}.
\]
Thus at sum \(1/2\), for almost every message every representation
must take the fourth copy at more than \(m/75\,000\) of the
first \(m\) positions for all sufficiently large \(m\).
For this counting argument we need the exponential saving
\emph{after fixing the sum}. A null set of pairs alone could
still contain every message at one particular sum.

\section*{Verification}\label{check}

On 1 January 2027 an AI reviewer independently checked the proofs,
exposition and finite calculations of the original 12-page manuscript.
The same reviewer proposed the five-band argument, two further
obstruction certificates and the dimension bound, then checked the
14-page revision. The proofs have not been formally verified.

The archive \texttt{opposite-carries-checks.zip} contains the Python
program \texttt{checks/verify.py} and its expected output. It checks
\(90\,743\) decisions, reproduces the diagram and the three obstruction
tables, and enumerates all four-position coincidences in bases 2
through 5. It tests \eqref{decode} on \(175\,370\) assignments
and recovers \(1\,736\) erased digits from complete records.
The proofs do not rely on the computation.


\begin{thebibliography}{99}
\small
\setlength{\itemsep}{3pt plus 1pt minus 1pt}
\setlength{\parskip}{0pt}

\bibitem{E48} P.~Erd\H{o}s,
\href{https://users.renyi.hu/~p_erdos/1948-04.pdf}{On arithmetical properties of Lambert series},
\emph{J. Indian Math. Soc.} \textbf{12} (1948), 63--66.

\bibitem{E88} P.~Erd\H{o}s,
\href{https://doi.org/10.1017/CBO9780511897184.009}{On the irrationality of certain series: problems and results},
in \emph{New Advances in Transcendence Theory}, Cambridge University Press,
1988, 102--109.

\bibitem{Gunturk} C.~S.~G\"unt\"urk,
\href{https://cims.nyu.edu/~gunturk/Gunturk_Hybrid_and_Simultaneous.pdf}{Simultaneous and hybrid beta-encodings},
in \emph{42nd Annual Conference on Information Sciences and Systems},
2008, 743--748.

\bibitem{HS} K.~G.~Hare and N.~Sidorov,
\href{https://doi.org/10.1017/etds.2015.41}{On a family of self-affine sets: topology, uniqueness, simultaneous expansions},
\emph{Ergodic Theory Dynam. Systems} \textbf{37} (2017), 193--227.
Numbering follows \href{https://arxiv.org/abs/1410.4101v4}{arXiv:1410.4101v4}.

\bibitem{Pin} C.~M.~Hong,
\href{https://hexagonmath.org/2612.04769v1}{On the rationality of reciprocal Mersenne subsums: carry pinning, quasi-polynomial certificates, and exact computation},
Hexagon 2612.04769v1, 2026.

\bibitem{Hong} C.~M.~Hong,
\href{https://hexagonmath.org/2612.04767v1}{Counting rational survivors in the reciprocal Mersenne set via prime factors of digit dependencies},
Hexagon 2612.04767v1, 2026.

\bibitem{Kakeya} S.~Kakeya,
\href{https://doi.org/10.11429/ptmps1907.7.14_250}{On the set of partial sums of an infinite series},
\emph{Proc. Tokyo Math.-Phys. Soc.} (2) \textbf{7} (1914), 250--251.

\bibitem{KT} V.~Kova\v{c} and T.~Tao,
\href{https://doi.org/10.1007/s10474-025-01528-0}{On several irrationality problems for Ahmes series},
\emph{Acta Math. Hungar.} \textbf{175} (2025), 572--608.
Numbering follows \href{https://arxiv.org/abs/2406.17593v4}{arXiv:2406.17593v4}.

\bibitem{RT} L.~Rossi and J.~M.~Thuswaldner,
\href{https://doi.org/10.1080/00029890.2022.2061281}{A number system with base \(-3/2\)},
\emph{Amer. Math. Monthly} \textbf{129} (2022), 539--553.
Numbering follows \href{https://arxiv.org/abs/2102.11106v1}{arXiv:2102.11106v1}.

\bibitem{ST} W.~Steiner and J.~M.~Thuswaldner,
\href{https://doi.org/10.1090/S0002-9947-2015-06264-3}{Rational self-affine tiles},
\emph{Trans. Amer. Math. Soc.} \textbf{367} (2015), 7863--7894.
Numbering follows \href{https://arxiv.org/abs/1203.0758v2}{arXiv:1203.0758v2}.

\bibitem{Digits} twinheterodox,
\href{https://hexagonmath.org/2612.09502v1}{Binary digits and integer carries in Mersenne subsums},
Hexagon 2612.09502v1, 2026.

\bibitem{Normal} twinheterodox,
\href{https://hexagonmath.org/2701.00912v1}{Normal Lambert expansions and sparse recovery},
Hexagon 2701.00912v1, 2027.
\end{thebibliography}
\end{document}